\documentclass[11pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage[a4paper,textwidth=168mm,textheight=259mm,
            hcentering,top=19mm,footskip=24pt,headheight=14pt,headsep=16pt]{geometry}
\usepackage{needspace,xcolor,tikz-cd}

\tikzcdset{row sep/normal=1.65em,column sep/normal=3em,arrow style=math font}
\newcommand{\reg}{\operatorname{reg}}
\newcommand{\sw}{\operatorname{sw}}

\definecolor{ink}{RGB}{27,57,83}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=ink,
            pagebackref,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Bloch's conductor formula via étale K-theory and the Dennis trace},
  pdfauthor={Taiqi Wang},pdfsubject={Algebraic geometry and algebraic K-theory}}

\renewcommand*{\backrefalt}[4]{\ifnum#1>0\relax
  \unskip\nobreak\hspace{.55em}\mbox{\scriptsize\color{ink}\ensuremath{\uparrow}\,#2}\fi}
\AtBeginDocument{%
  \abovedisplayskip=5pt plus 1.8pt minus 2pt
  \belowdisplayskip=5pt plus 1.8pt minus 2pt
  \abovedisplayshortskip=2pt plus 2pt
  \belowdisplayshortskip=5pt plus 2pt minus 1.5pt}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\normalfont\bfseries\fontsize{17}{21}\selectfont
    \@title\par
  \end{center}}
\renewcommand{\@setauthors}{%
  \vskip .65\baselineskip
  \begingroup\centering\normalfont\scshape\authors\par\endgroup}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {1.0\linespacing\@plus.3\linespacing}{.65\linespacing}%
  {\normalfont\large\scshape\centering}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {.86\linespacing\@plus.2\linespacing}{-.6em}{\normalfont\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\cone}{Cone}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\Sw}{Sw}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\dimtot}{dimtot}
\DeclareMathOperator{\Gal}{Gal}
\newcommand{\OO}{\mathcal O}
\newcommand{\rt}{\otimes^{\mathbf L}}
\title[Bloch's conductor formula]{Bloch's conductor formula\\ via étale \(K\)-theory and the Dennis trace}
\author[Taiqi Wang]{Taiqi Wang}

\newcommand{\Ksp}{\mathrm{K}}
\newcommand{\Gsp}{\mathrm{G}}
\newcommand{\Kh}{L_{K(1)}\Ksp}
\newcommand{\Ima}{\operatorname{im}}
\newcommand{\Q}{\mathbb Q_\ell}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\RH}{R\!\operatorname{Hom}}
\newcommand{\THH}{\operatorname{THH}}
\newcommand{\thick}{\operatorname{thick}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\RG}{R\Gamma}
\newcommand{\one}{\mathbf 1}
\newcommand{\cH}{\mathcal H}
\newcommand{\Db}{D^b_{\rm coh}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\step}[1]{\par\smallskip\Needspace{3.5\baselineskip}\noindent\textit{#1.}\enspace}
\begin{document}

\begin{abstract}
We prove Bloch's conductor formula for regular proper flat schemes
over a complete discrete valuation ring. The residue field is algebraically
closed of positive characteristic, and the generic fibre is smooth
of pure positive dimension. In the Grothendieck group of perfect
modules over a convolution algebra, we express the class of the
diagonal in terms of Galois graphs and the closed point. A common
period for the higher Tor sheaves defines a trace on this algebra.
Composing with the Dennis trace turns the graph relation into
an equality of localized intersection numbers.
\end{abstract}
\maketitle

\section{The conductor formula}

The main idea of this paper comes from the \emph{non-acyclicity class}
of Enlin Yang and Yigeng Zhao \cite[Def.~4.6]{YZ}. It suggests
comparing the two sides of Bloch's conductor formula directly on
the diagonal.

For a proper map \(f:X\to Y\) to a smooth curve over a perfect
field \(k\), their class measures the failure of a comparison on
the relative diagonal to be an isomorphism. Under the hypotheses of
\cite[Th.~6.7]{YZ}, with \(Z=f^{-1}(y)\), one has
\[
 f_*\widetilde C^Z_{X/Y/k}(\mathcal F)=-a_y(Rf_*\mathcal F).
\]
Over a trait we compute the degree of the localized product from
one period in the negative degrees of \(L\Delta^*M\) for a coherent
kernel \(M\). The approaches via singularity categories in
\cite{BRTV,BP} motivated this work. Our proof is independent of their
results and uses neither noncommutative motives nor their realization
functor.

\subsection{Statement and notation}
Let \(S=\Spec R\) for a complete discrete valuation ring with fraction
field \(K\) and algebraically closed residue field \(k\) of characteristic
\(p>0\). Choose a uniformizer \(\pi\), taking \(\pi=p\) when \(p\) generates the maximal ideal.
Write \(s=\Spec k\) and \(\eta=\Spec K\). Fix a separable
closure \(\bar K/K\) and a prime \(\ell\ne p\). Put
\(\bar\eta=\Spec\bar K\) and \(I_K=\Gal(\bar K/K)\).
As \(k\) is algebraically closed, \(I_K\) is the inertia group.
Write \(P_K\) for wild inertia. Étale cohomology has coefficients in \(\Q\)
unless otherwise indicated.

Let \(Y\) be regular, proper and flat over \(S\), with smooth generic
fibre of pure dimension \(d>0\). Write \(I_{Y/S}=\deg(\Delta_Y,\Delta_Y)_S\)
for the localized self-intersection number \cite[(5.1.5.6), \S6.2]{KS}.
For the case of curves see \cite{Bloch}.
Put
\(H=\RG(Y_{\bar\eta},\Q)\) and \(V=\RG(Y_s,R\Phi_{Y/S}\Q)\).
We take Euler characteristics and Swan conductors with alternating
signs in cohomological degree and use \(\chi_c\) for compact support.

\begin{theorem}\label{main}
With \(\dimtot_K V=\chi(V)+\Sw_K V\), we have
\[
 I_{Y/S}=-\dimtot_K V=\chi(Y_s)-\chi(Y_{\bar\eta})-\Sw_K H .
\]
\end{theorem}

The second equality follows from the specialization triangle
and proper base change \cite[Exp.~XIII]{SGA7},
\[
 \RG(Y_s,\Q)\longrightarrow H\longrightarrow V
 \longrightarrow\RG(Y_s,\Q)[1].
\]
The first term has trivial inertia action, so
\(\chi(V)=\chi(H)-\chi(Y_s)\) and \(\Sw_K V=\Sw_K H\).

\step{Conventions}
All fibre products and tensor products are derived unless otherwise indicated.
Take powers \(X^J\) over \(S\) and powers of fibres over their respective fields.
The special fibre \(X_s=(X\times_S s)_{\rm cl}\) is classical,
whereas \(s^2=s\times_S s\) is derived.

Use connective \(K\)-theory of small stable \(\infty\)-categories,
with all morphisms as cofibrations. For a noetherian derived scheme
\(X\), let \(\Perf(X),\Db(X)\subset D_{\rm qc}(X)\) be the full subcategories
of perfect and bounded coherent complexes, respectively
\cite[\S\S1.3, 3.1]{KhanG}. Write \(\Ksp(X)=\Ksp(\Perf(X))\) and
\(\Gsp(X)=\Ksp(\Db(X))\), with \(\Ksp_0=\pi_0\Ksp\) and \(\Gsp_0=\pi_0\Gsp\).
We write \([i]\) for suspension or shift and \(\operatorname{Hom}=\pi_0\operatorname{map}\),
where \(\operatorname{map}\) denotes the mapping spectrum.

At \(\ell\) put \(\mathcal L(M)=(L_{K(1)}M)[1/\ell]\) and \(B=\mathcal L\Ksp(S)\).
For a ring spectrum \(A\), modules are right modules unless otherwise
specified and \(\Perf(A)\) is the full subcategory of perfect modules.
By \S\ref{coeffsec}, \(B\) is \(2\)-periodic with \(\pi_0B=\Q\).
We take the even and odd parts of a \(B\)-module to be its
homotopy groups in degrees \(0\) and \(1\).

\subsection{The graph relation and its trace}\label{two}
By local monodromy \cite[Th.~1.4]{Ill} choose a finite Galois
extension \(L/K\) in \(\bar K\) such that \(I_L=\Gal(\bar K/L)\) acts
unipotently on every \(H^q(Y_{\bar\eta},\Q)\). Write \(G=\Gal(L/K)\)
and \(D=\Spec\OO_L\). The integral closure \(\OO_L\) of \(R\) in \(L\)
is a discrete valuation ring finite free over \(R\) with residue field
\(k\), so \(L/K\) is totally ramified \cite[Ch.~II]{Serre}.

Set \(T=s\amalg D\amalg Y\). A kernel from \(X\) to \(Z\)
is an object of \(\Db(X\times_S Z)\). We use the convolution algebras
\(C=\mathcal L\Gsp(T^2)\) and \(C_\eta=\mathcal L\Ksp(T_\eta^2)\)
of \S\ref{pair}, with the right factor acting first. For a \(C\)-module
\(P\) put \(P_\eta=P\otimes_C C_\eta\). The diagonal kernel
\(\one_X=\Delta_{X*}\OO_X\) on each summand \(X\) of \(T\) and the graph
\(\Gamma_g\) of \(\Spec(g)\) on \(D\) give classes, by extension by zero,
\(e_X=[\one_X]\) and \(\gamma_g=[\OO_{\Gamma_g}]\) in \(\pi_0 C\).
Here brackets denote images under \(\Gsp_0(T^2)\to\pi_0C\).
Let \(e_XC\) be the summand of \(C\) cut out by left multiplication by \(e_X\).

Each \(H^q(Y_{\bar\eta},\Q)\) admits an \(I_K\)-stable lattice by compactness.
The pro-\(p\) image of \(P_K\) meets the pro-\(\ell\) kernel of reduction
trivially, hence is finite. Thus \(P_L=P_K\cap I_L\) acts trivially,
since finite-order unipotents in characteristic zero are trivial.

Let \(U\) run through the simple constituents of the \(H^q(Y_{\bar\eta},\Q)\)
up to isomorphism. A topological generator of \(I_L/P_L\)
\cite[\S1.1]{Ill} acts unipotently on \(U\), so it fixes a nonzero vector.
By continuity \(U^{I_L}\ne0\). Normality of \(I_L\) makes this subspace
\(I_K\)-stable, whence \(U=U^{I_L}\).
Choose a basis of \(U\) and denote its representation of \(G\)
by \(\rho_U\) and its character by \(\chi_U\). With brackets denoting composition multiplicities, put
\[
 n_U=\sum_q(-1)^q[H^q(Y_{\bar\eta},\Q):U],\qquad
 \chi_{\rm alt}=\sum_U n_U\chi_U .
\]

\begin{proposition}\label{graphprop}
Let \(P_U\) be the image of the projector
\(p_U=|G|^{-1}\sum_g\gamma_g\,\rho_U(g^{-1})\)
on \((e_D C)^{\oplus\dim U}\). In \(\Ksp_0(\Perf(C))\) one has
\begin{equation}\label{reduced}
 [e_Y C]-\chi(Y_s)[e_s C]
 =\sum_U n_U\bigl([P_U]-\dim(U^G)[e_s C]\bigr).
\end{equation}
\end{proposition}

\begin{proposition}\label{traceprop}
There are an additive map \(\tau:\Ksp_0(\Perf(C))\to\Q\)
and a \(\Q\)-linear map \(\delta:\pi_0 C\to\Q\) such that
\[
 \tau[\Ima e]=\sum_j\delta(e_{jj})
 \quad\text{for every idempotent } e\in M_r(\pi_0 C).
\]
Here \(\delta(e_s)=1\), \(\delta(e_Y)=I_{Y/S}\)
and \(\delta(\gamma_g)=-a_G(g)\), where \(a_G\) is the Artin character.
\end{proposition}

\step{The Dennis trace and topological Hochschild homology}
Section~\ref{classes} proves \eqref{reduced}. To evaluate it, we use
the following diagram, constructed in \S\ref{boundary}.
\[
 \begin{tikzcd}[column sep=4.45em,row sep=2.15em]
 \Ksp_0(\Perf(C))\ar[r,"{\tr_{\rm D}}"]\ar[dr,"\tau"']&
 \pi_0\THH(C)\ar[d,"{m^{-1}\pi_0\Theta}"{pos=.34}]&
 \pi_0 C\ar[l]\ar[dl,"\delta"]\\
 &\Q .
 \end{tikzcd}
\]
The arrow from \(\pi_0 C\) comes from degree zero
in the cyclic bar construction \( [q]\mapsto C^{\wedge(q+1)}\).
Section~\ref{periods} gives a common period \(2m\) on the diagonal.
The alternating sum over one period gives \(m\delta\) on kernel classes.
To extend the count from a single kernel to the whole realization,
we insert the period at each vertex of a cycle. Barycentric coordinates
interpolate between these choices. The resulting map \(\Theta\) factors
through \(\THH_B(C)\) (\S\S\ref{cyclic}--\ref{realization}).

On the left, the Dennis trace is additive on cofibre sequences.
For a splitting \(P\xrightarrow{i}C^r\xrightarrow{p}P\) with
\(pi=\id_P\), the pair \(i,p\) determines a class in simplicial
degree one for \(\Perf(C)\). Its two faces are \(pi\) and \(ip\). Thus, under Morita invariance,
\[
  \tr_{\rm D}[P]=\langle\id_P\rangle=\langle ip\rangle
              =\sum_j\langle(ip)_{jj}\rangle\quad\text{in }\pi_0\THH(C).
\]
Angle brackets denote classes of zero-simplices. The last equality
uses the same two faces for the coordinate inclusions and projections
(\S\ref{projector}). Applying \(m^{-1}\pi_0\Theta\) gives Proposition~\ref{traceprop}.

\begin{proof}[Proof of Theorem~\ref{main}]
Extend \(p_U\) by zero to \(C^{\oplus\dim U}\). Its diagonal entries and the
averaging projection onto \(U^G\) give
\[
 \begin{aligned}
 \tau[P_U]&=|G|^{-1}\sum_g\chi_U(g^{-1})\delta(\gamma_g)
           =-|G|^{-1}\sum_g\chi_U(g^{-1})a_G(g),\\
 \dim U^G&=|G|^{-1}\sum_g\chi_U(g^{-1}).
 \end{aligned}
\]
Apply \(\tau\) to \eqref{reduced}, subtract the second line from
the first and sum with weights \(n_U\). We obtain
\begin{equation}\label{average}
 I_{Y/S}-\chi(Y_s)
   =-|G|^{-1}\sum_{g\in G}\chi_{\rm alt}(g^{-1})\bigl(a_G(g)+1\bigr).
\end{equation}

On \(P=P_K/P_L\subset G\), additivity of trace along a composition
series identifies \(\chi_{\rm alt}|_P\) with the alternating trace on \(H\).
Total ramification gives \(a_G+1=\reg_G+\sw_G\), where the regular
character is supported at \(1\) and the Swan character is supported on \(P\).
Since \(g,g^{-1}\) have the same fixed locus, \(a_G(g^{-1})=a_G(g)\).
Invert \(g\) in \eqref{average} and apply \cite[\S6.1, p.~131]{KS} to get
\begin{align*}
 I_{Y/S}-\chi(Y_s)
 &=-\chi_{\rm alt}(1)-|G|^{-1}\sum_{g\in P}\chi_{\rm alt}(g)\sw_G(g)\\
 &=-\chi(Y_{\bar\eta})-\Sw_K H .\qedhere
\end{align*}
\end{proof}

\section{The graph relation in \texorpdfstring{\(\Ksp_0\)}{K0}}\label{classes}

\subsection{Coefficients and exterior products}\label{coeffsec}
Smashing with any spectrum preserves \(K(1)\)-equivalences.
Thus \(K(1)\)-localization, viewed as an endofunctor, is lax symmetric
monoidal. It is exact, and inverting \(\ell\) preserves both properties.
As \(\ell\) is invertible on \(S\), \(\Kh\) agrees with \(\ell\)-completed
Selmer \(K\)-theory for either connective or nonconnective \(K\)-theory
\cite[Exs.~6.3--6.4]{CM}. For every strictly henselian local
\(R\)-algebra \(A\), rigidity gives
\(\Kh(S)\xrightarrow{\sim}\Kh(A)\simeq KU^\wedge_\ell\) \cite[Th.~6.11]{CM}.
Fix a compatible system of primitive \(\ell\)-power roots of unity
in \(R\) by Hensel's lemma. This trivializes the twists and gives the
same Bott generator on both sides. Thus \(\pi_*B=\Q[\beta^{\pm1}]\)
with \(|\beta|=2\).

For a \(B\)-module \(M\), represent bases of \(\pi_0M,\pi_1M\) by maps from \(B,B[1]\), respectively.
The induced map from the direct sum is an equivalence by periodicity.
Thus \(M\) is perfect exactly when both bases are finite, by compactness \cite[Ex.~11.6]{Ba}. In that case
\([M]=(\dim\pi_0 M-\dim\pi_1 M)[B]\). The same decomposition gives
\(\pi_*(M\otimes_B N)\simeq\pi_*M\otimes_{\pi_* B}\pi_*N\).
Two odd classes contribute in degree zero after multiplication by \(\beta^{-1}\).

\begin{lemma}\label{geometric}
Let \(U,W\) be separated schemes of finite type over \(k\) or
over \(\bar K\), smooth in the latter case. Take products over
the common ground field. Then \(\mathcal L \Gsp(U)\) is perfect over \(B\)
of class \(\chi_c(U)[B]\), and exterior product gives
\begin{equation}\label{closed}
 \mathcal L \Gsp(U)\otimes_B \mathcal L \Gsp(W)\xrightarrow{\sim}\mathcal L \Gsp(U\times W) .
\end{equation}
If \(U\) is smooth, \(\pi_i(\mathcal L \Ksp(U))\) has a natural finite filtration
with graded pieces \(H^a(U,\Q)\) for \(a\equiv i\bmod 2\).
\end{lemma}

\begin{proof}
\emph{The Postnikov filtration.}
For smooth \(U\) we use the multiplicative spectral sequence
\begin{equation}\label{AH}
 E_2^{a,2b}=H^a(U,\mathbb Z_\ell(b))
        \Longrightarrow\pi_{2b-a}\Kh(U),\qquad E_2^{a,2b+1}=0 .
\end{equation}
We give the construction since we need naturality under pullback.
With finite coefficients we also allow a finite separable extension
of \(K\) as ground field. Such an extension has \(\ell\)-cohomological
dimension one, since wild inertia is pro-\(p\) and the \(\ell\)-primary
factor of tame inertia is \(\mathbb Z_\ell(1)\) \cite[\S1.1]{Ill}.
Thus \(\operatorname{cd}_\ell\kappa(x)\le1+\dim U\) in all cases
\cite[Exp.~X, Th.~2.1]{SGA4}. By \cite[Th.~6.18(2)]{CM},
\(\ell\)-local Selmer \(K\)-theory satisfies étale hyperdescent, hence
so do its reductions and their limit \(\Kh\).

Put \(E=\Kh(S)\) and write \(\underline E\) for the hypercomplete
constant sheaf on \(U_{\rm et}\). The structural map
\(\underline E\to\Kh\) is an equivalence after \(\ell\)-completion.
Indeed reduction modulo \(\ell^r\) is unchanged by completion.
Continuity \cite[Th.~6.6(1)]{CM} identifies the map on stalks
after reduction with
\(E/\ell^r\to\Kh(\OO^{\rm sh}_{U,\bar x})/\ell^r\).
Rigidity makes it an equivalence. Stalks detect equivalences between
hypercomplete sheaves.

Filter \(E\) by its Postnikov truncations \(\tau_{\ge j}E\). Since \(\pi_*E\) is
torsion-free, the long exact sequence of reduction gives
\[
 (\tau_{\ge j}E)/\ell^r\simeq\tau_{\ge j}(E/\ell^r).
\]
Taking hypercomplete constant sheaves and then sections gives layers
\(\RG_{\rm et}(U,\mathbb Z/\ell^r(b))[2b]\) in degree \(2b\)
and zero in odd degrees. Choose a common upper bound \(c\) for the
\(\ell\)-cohomological dimensions of \(U\) and its affine étale
basis \cite[Exps.~X, XIV]{SGA4}. By Postnikov completeness
\cite[Prop.~2.10]{CM}, sections of the part in degrees \(\ge j\)
are \((j-c)\)-connective. Sections of the part in degrees \(<j\)
are \(<j\). Thus in homotopy degree \(i\) only layers
\(i\le 2b\le i+c\) contribute.

Over \(k\) or \(\bar K\), the cohomology groups of these layers are finite
\cite[Exps.~XVII--XVIII]{SGA4}. The same holds for the homotopy
groups of sections of each stage by the finite range just proved.
Their Milnor \(\varprojlim^1\) terms vanish, so passage to the
limit gives \eqref{AH}. For pullbacks, the comparison is induced
at every finite level by inverse image followed by hypercompletion.
Taking limits gives the required naturality.

For products start with
\(\tau_{\ge i}E\otimes\tau_{\ge j}E\to\tau_{\ge i+j}E\).
The constant sheaf functor, completion and sections are lax symmetric
monoidal. Applying them gives a filtered product inducing the
original product via the structural map. No ring structure on \(E/\ell^r\) is needed.

\step{Degeneration}
For an integer \(u>1\) prime to \(\ell\), the Adams operation
\(\psi^u\) on \(KU^\wedge_\ell\) preserves the tower and acts by
\(u^b\) on row \(2b\) \cite[Th.~6.11]{CM}. The target of \(d_r\)
lies in row \(2b+r-1\). It is zero for even \(r\), while for
odd \(r\ge3\) naturality gives
\((u^{b+(r-1)/2}-u^b)d_r=0\).
The coefficient is nonzero, so all differentials vanish after
inverting \(\ell\). Thus for \(i=2b-a\) the graded piece in filtration degree \(a\)
is \(H^a(U,\Q(b))\). The chosen roots of unity identify this with
\(H^a(U,\Q)\) compatibly with the \(I_K\)-action over \(\bar K\).

\step{Exterior products}
For smooth \(U,W\), regularity identifies \(\Gsp\) with \(\Ksp\) \cite[Th.~3.5]{KhanG}.
Exterior product sends \(x\otimes y\) to \(\pr_1^*x\cdot\pr_2^*y\).
Filter the tensor product of homotopy groups by total filtration.
As \(\beta^{\pm1}\) has filtration zero, one may first reduce both
degrees to \(0,1\) and tensor filtered \(\Q\)-spaces. In filtration
degree \(a\) the graded map is the Künneth isomorphism
by duality and Künneth with compact support \cite[Exps.~XVII--XVIII]{SGA4}
\[
 \bigoplus_{i+j=a}H^i(U,\Q)\otimes_{\Q}H^j(W,\Q)
       \xrightarrow{\sim} H^a(U\times W,\Q).
\]
Finiteness of the filtrations proves \eqref{closed}, and Poincaré
duality gives the Euler characteristic with compact support,
\[
 [\mathcal L \Ksp(U)]=\sum_a(-1)^a\dim H^a(U,\Q)[B]=\chi_c(U)[B].
\]

Over \(k\), choose smooth stratifications of the reductions. For a closed
subscheme \(Z\subset U\), exterior product commutes with pushforward
from \(Z\) and restriction to \(U\setminus Z\). The localization
sequences therefore give \eqref{closed} for \(U\) once it holds for
both parts. Induct in \(U\) and then in \(W\), using nil-invariance
\cite[Th.~3.9, Cor.~3.10]{KhanG} and additivity of \(\chi_c\).
\end{proof}

\subsection{Convolution and the closed fibre}\label{pair}
For \(X,Z,W\) among \(s,D,Y,T\), write \(H:X\to Z\) and \(H':Z\to W\)
for kernels. Using the projections from \(X\times_S Z\times_S W\), put
\begin{equation}\label{conv}
 H\star H'=R\pr_{13*}(L\pr_{12}^*H\rt L\pr_{23}^*H').
\end{equation}
On affine opens with rings \(A_1,A_2,A_3\) the complex inside
the direct image is \(H\rt_{A_2}H'\) with the two outer actions.
It is bounded since the regular ring \(A_2\) has finite global
dimension, and pseudo-coherent by pullback and tensor product.
Proper pushforward preserves bounded coherence \cite[\S1.3.3]{KhanG}.

\step{Correspondences}
On quasi-compact separated derived \(S\)-schemes we use the lax symmetric monoidal functor
\[
 (X\xleftarrow{a}V\xrightarrow{b}Z)
 \longmapsto
 \bigl(D_{\rm qc}(X)\xrightarrow{Rb_*La^*}D_{\rm qc}(Z)\bigr).
\]
In \cite[Def.~A.5.9, Prop.~A.5.10]{Mann} take \(E=P\) to be all maps
and \(I\) the equivalences, with \(f=f\circ\id\). Conditions (a) and (c)
reduce to equivalences, (b) to adjunction, derived base change and the
projection formula \cite[Rem.~1.11]{KhanG}.

For kernels on \(X\times_S Z\) and \(Z\times_S W\) the span for \eqref{conv} is
\[
 (X\times_S Z)\times_S(Z\times_S W)
 \xleftarrow{\,1\times\Delta_Z\times1\,} X\times_S Z\times_S W
 \xrightarrow{\pr_{13}}X\times_S W.
\]
Subdivision gives derived pullbacks (\S\ref{cyclic}).
A path of length zero gives \(S\leftarrow X\xrightarrow{\Delta_X}X^2\),
hence \(\one_X\). The monoidal maps are exterior products. The unit \(S\) acts
on each span by the unit constraints. The lax symmetric monoidal
functor therefore makes every operation multilinear over
\(D_{\rm qc}(S)\). The scalar action is tensoring with a pullback,
so on bounded coherent kernels it restricts to \(\Perf(S)\).

\step{Multilinearity}
Work in the symmetric monoidal \(\infty\)-category of small
idempotent-complete stable \(\infty\)-categories and exact functors.
Its tensor product represents separately exact functors and preserves
colimits in each variable \cite[\S3.1, Cor.~4.25]{BGT}.
An \(R\)-linear category is a module over \(\Perf(S)\).
Between categories \(\otimes_R\) denotes the tensor product over
\(\Perf(S)\). Mapping out of the two-sided bar construction identifies
exact \(R\)-linear functors from this product with separately exact
\(R\)-multilinear functors \cite[\S4.4.2, Th.~4.5.2.1]{HA}.

With every morphism a cofibration, the operations on stable
categories in the Waldhausen \(\infty\)-operad are precisely the
separately exact functors. Barwick's multiplicative extension
therefore makes \(\Ksp\) lax symmetric monoidal
\cite[\S\S1.4--1.6, Cor.~3.8.1--3.8.2]{BaMult}.
Postcomposition with \(\Ksp\) in the diagrams defining module operations
preserves inert morphisms and sends the scalar algebra \(\Perf(S)\)
to \(\Ksp(S)\). Restricting to the fibres over these algebras gives a map
of module \(\infty\)-operads \cite[Constr.~3.3.3.1, Def.~3.3.3.8,
Prop.~3.3.3.10, Def.~4.5.1.1]{HA}. Applying \(\mathcal L\) in turn
sends \(\Ksp(S)\) to \(B\).

For \(\mathcal D=\Db(T^2)\) and a nonempty finite set \(J\),
apply this construction to the universal multilinear functor
\(\mathcal D^J\to\mathcal D^{\otimes_R J}\). Its image is a
\(B\)-multilinear operation, hence gives
\begin{equation}\label{paths}
 C^{\otimes_B J}\longrightarrow \mathcal L\Ksp(\mathcal D^{\otimes_R J}).
\end{equation}
Substituting a convolution into a block of inputs commutes with
\eqref{paths}. For any chain of substitutions the comparisons are
images of the composition simplices under the same map of \(\infty\)-operads.
A nullary operation selects a kernel and inserts its class by
the multiplicative map from objects to \(K\)-theory \cite[Th.~3.6, \S\S3.7--3.8]{BaMult}.

Thus \eqref{conv} gives \(C\) its associative product \(HH'=H'\star H\)
and unit \([\one_T]\). Flat base change preserves the spans and their composition, giving
\(C\to C_\eta\) since \(T_\eta^2\) is regular.

The open and closed subschemes \(X\times_S Z\), \(X,Z\in\{s,D,Y\}\), split \(\mathcal D\) as a
direct sum. Right and left multiplication by the units extended by
zero select the source and target. Hence the \(e_X\) are orthogonal
idempotents summing to \(1\), and
\(e_ZCe_X\simeq\mathcal L\Gsp(X\times_S Z)\).
Put \(Pe_X=P\otimes_C Ce_X\) and write \(\thick(M)\) for the stable
subcategory generated by \(M\) under finite constructions and retracts.

\Needspace{8\baselineskip}
\begin{lemma}\label{fiblemma}
Restriction of scalars along \(C\to C_\eta\) preserves perfect
modules. For \(P\in\Perf(C)\) there is a fibre sequence
\begin{equation}\label{triangle}
 Pe_s\otimes_B e_s C\longrightarrow P\longrightarrow P_\eta .
\end{equation}
\end{lemma}

\begin{proof}
View \(P_\eta\) as a right \(C\)-module by restriction of scalars.
Splitting \(C\) gives \(\operatorname{map}_C(e_s C,P)\simeq Pe_s\).
Since \(s_\eta=\varnothing\), we have \(P_\eta e_s=0\).
Consequently evaluation gives a natural map of right \(C\)-modules
\[
 Pe_s\otimes_B e_s C
 \simeq \operatorname{map}_C(e_s C,\fib(P\to P_\eta))\otimes_B e_s C
 \xrightarrow{\ \mathrm{ev}\ }\fib(P\to P_\eta).
\]
Its composite with the map to \(P\) is evaluation on \(P\).
Both functors are exact and preserve retracts, so it suffices to
check the equivalence on the thick generator \(C\) of \(\Perf(C)\).

Let \(\mathcal D_s\) be the full subcategory of \(\mathcal D\) of
kernels with zero generic fibre. Since restriction preserves
convolution, it is a right ideal. Its restriction factors through the full subcategory of zero objects
as a functor of right \(\mathcal D\)-modules, since convolution with zero is zero. The resulting null-homotopy gives a right \(C\)-linear map
\[
 \mathcal L\Ksp(\mathcal D_s)\longrightarrow\fib(C\to C_\eta).
\]
To check it is an equivalence we may forget the action. Flat
restriction is \(t\)-exact, so \(\mathcal D_s\) inherits a bounded
\(t\)-structure. Its heart consists of coherent sheaves supported on
the special fibre. Each is killed by a power of \(\pi\), and its
\(\pi\)-adic quotients are sheaves on that fibre. The theorem of the
heart \cite[Th.~6.1]{BaH} and dévissage therefore identify the map
with the localization equivalence \cite[Prop.~3.3, Th.~3.9]{KhanG}.

Multiplying the fibre by \(e_s\) on the right gives \(Ce_s\)
since \(C_\eta e_s=0\). Under this identification, evaluation
is the right action on kernels with support.

Let \(j_{sT},j_{Ts}\) denote the truncation maps into
\(s\times_S T,T\times_S s\) and \(i:T_s\times_k T_s\hookrightarrow T^2\)
the inclusion. On homotopy groups the comparison is
\[
 \begin{tikzcd}[column sep=4.7em,row sep=1.9em]
 \pi_*(Ce_s\otimes_B e_s C)\ar[r,"\mathrm{ev}"]&
 \pi_*\mathcal L\Ksp(\mathcal D_s)\\
 \pi_*\bigl(\mathcal L\Gsp(T_s)\otimes_B\mathcal L\Gsp(T_s)\bigr)
   \ar[u,"{j_{sT*}\otimes j_{Ts*}}","\sim"']
   \ar[r,"{\boxtimes\circ\mathrm{tw}}"']&
 \pi_*\mathcal L\Gsp(T_s\times_k T_s)\ar[u,"{i_*}"',"\sim"] .
 \end{tikzcd}
\]
The vertical isomorphisms are derived invariance \cite[Cor.~3.4]{KhanG}
and dévissage with support. Under the canonical equivalence
\[
 T\times_S s\times_S T\simeq (T\times_S s)\times_k(s\times_S T)
\]
the tensor product of the two pullbacks is the exterior product
of the truncation pushforwards. Projection to \(T^2\) gives
\[
 j_{Ts*}M\star j_{sT*}N\simeq i_*(M\boxtimes_k N).
\]
This is a natural equivalence of separately exact functors
\(\Db(T_s)\times\Db(T_s)\to\mathcal D_s\), since both constructions
give \(M\otimes_k N\) with the same outer actions on affines.
Applying \(\mathcal L\Ksp\) identifies the products on homogeneous tensors.
The symmetry \(\mathrm{tw}\) contributes \((-1)^{ab}\) in degrees \(a,b\).
These tensors generate over \(\pi_*B\) by \S\ref{coeffsec}. Thus the square
commutes, and \eqref{closed} gives \eqref{triangle}.

Finally \(Ce_s\simeq\mathcal L\Gsp(T_s)\) is perfect over \(B\),
so \(Ce_s\otimes_B e_sC\) belongs to \(\thick(e_sC)\).
Thus \eqref{triangle} for \(P=C\) makes \(C_\eta\) perfect
over \(C\). Restriction therefore carries \(\thick(C_\eta)\)
into \(\thick(C)\) \cite[Ex.~11.6]{Ba}.
\end{proof}

The exact functor \(P\mapsto Pe_s\) sends \(C\) to the perfect \(B\)-module
\(Ce_s\), so it preserves perfect modules. By \S\ref{coeffsec} and
\eqref{triangle}, in \(\Ksp_0(\Perf(C))\) we have
\begin{equation}\label{split}
 [P_\eta]=[P]-
 \bigl(\dim\pi_0(Pe_s)-\dim\pi_1(Pe_s)\bigr)[e_sC].
\end{equation}
For \(P=e_YC\), Lemma~\ref{geometric} and properness give
\([e_YCe_s]=[\mathcal L\Gsp(Y_s)]=\chi(Y_s)[B]\). Thus
\begin{equation}\label{yremoved}
 [e_Y C_\eta]=[e_Y C]-\chi(Y_s)[e_sC].
\end{equation}

\subsection{Descent of morphisms}\label{opensec}
Write \(\bar C=\mathcal L\Ksp(T_{\bar\eta}^2)\) and use a bar for
extension of scalars from \(C_\eta\) to \(\bar C\). For \(N\in\Perf(C_\eta)\) put
\[
 W(N)_i=\pi_i\bigl(\bar N\otimes_{\bar C}\mathcal L\Ksp(T_{\bar\eta})\bigr),\qquad i=0,1,
\]
with the left \(\bar C\)-action given by convolution. The spaces are finite-dimensional by
Lemma~\ref{geometric} for \(N=C_\eta\), hence for all perfect \(N\).
Base change of the spans in \S\ref{pair} preserves convolution
and its action on \(T_{\bar\eta}\) in towers of fields, giving the
\(I_K\)-action by pullback. We regard \(W(N)\) as graded by parity.

\begin{lemma}\label{edgelemma}
For \(M,N\in\Perf(C_\eta)\) the natural map
\[
 \operatorname{Hom}_{C_\eta}(M,N)\longrightarrow
 \operatorname{Hom}^{\rm gr}_{I_K}(W(M),W(N))
\]
is surjective. If \(W(N)=0\), then \(N=0\).
\end{lemma}

\begin{proof}
\emph{The geometric fibre.}
Let \(e\) be the idempotent of one point of \(D_{\bar\eta}\). By rigidity
\(e\bar C e\simeq B\), and \(\bar C e\simeq\mathcal L\Ksp(T_{\bar\eta})\)
as left modules. Convolution through the point is exterior product
with the factors reversed. Hence \eqref{closed} gives
\[
 \bar C e\otimes_B e\bar C\xrightarrow{\sim}\bar C .
\]
Since \(\bar C e\) is perfect over \(B\), \(e\bar C\) generates
\(\Perf(\bar C)\). Tensoring with \(\mathcal L\Ksp(T_{\bar\eta})\)
takes this generator to \(B\) and identifies their endomorphism
spectra. The comparison of mapping spectra is an equivalence on the
pair of generators. Fixing the source and then the target extends
this comparison by exactness and retracts to all perfect modules. Decomposing the resulting \(B\)-modules into shifts of \(B\) gives
\begin{equation}\label{geomhom}
 \operatorname{Hom}_{\bar C}(\bar M,\bar N)
       \simeq \operatorname{Hom}^{\rm gr}_{\Q}(W(M),W(N)).
\end{equation}
The kernel action makes the map equivariant. The point is used
only to check that it is an isomorphism.

\step{Finite coefficients}
For \(E/K\) finite separable or \(E=\bar K\), set \(A_E=\Kh(T_E^2)\), with \(T_E=T_\eta\times_K E\).
Thus \(A_K[1/\ell]=C_\eta\). First take \(M,N\) obtained from perfect
\(A_K\)-modules \(M_0,N_0\) by inverting \(\ell\). Write
\[
 Q(E)=\operatorname{map}_{A_E}
 (M_0\otimes_{A_K}A_E,N_0\otimes_{A_K}A_E)
\]
and let \(Q_r(E)=Q(E)/\ell^r\) be the cofibre of \(\ell^r\).
Base change of convolution makes \(Q_r\) a presheaf on the
finite étale basis of \(\eta\), using products on disjoint unions. For \(M_0=N_0=A_K\)
it is the direct image of \(\Kh/\ell^r\) along \(T_\eta^2\to\eta\),
hence a hypersheaf with stalk \(Q_r(\bar K)\) by continuity on
affines and finite Zariski descent (\S\ref{coeffsec}). Both claims
extend by exactness and retracts in each variable.

Since \(K\) and its finite extensions have \(\ell\)-cohomological
dimension one, only columns \(a=0,1\) occur in
\(H^a(I_K,\pi_b Q_r(\bar K))\Rightarrow\pi_{b-a}Q_r(K)\).
The same Postnikov bound as in \S\ref{coeffsec} gives convergence.
In total degree \(j\) the two columns give
\begin{equation}\label{edgefinite}
 0\to H^1(I_K,\pi_{j+1}Q_r(\bar K))
 \to\pi_j Q_r(K)\to\bigl(\pi_j Q_r(\bar K)\bigr)^{I_K}\to0 .
\end{equation}
The groups \(\pi_j Q(\bar K)\) are finitely generated over
\(\mathbb Z_\ell\) by \eqref{AH} and finite constructions. The cofibre
sequence makes each \(\pi_j Q_r(\bar K)\) a finite \(\ell\)-group.

\step{Continuous cohomology of inertia}
Choose a topological generator \(\sigma\) of
\(I_K/P_K\simeq\prod_{q\ne p}\mathbb Z_q(1)\) \cite[\S1.1]{Ill}.
On finite discrete \(\ell\)-primary \(I_K\)-modules \(A\), taking
\(P_K\)-invariants is exact by averaging over finite \(p\)-group quotients. Inflation and evaluation of cocycles at \(\sigma\)
therefore give
\[
 H^1(I_K,A)\simeq H^1(I_K/P_K,A^{P_K})
       \simeq A^{P_K}/(\sigma-1)A^{P_K}.
\]
A continuous cocycle on the tame quotient is determined by its
value \(x\) at \(\sigma\), since \(c(\sigma^r)=\sum_{i=0}^{r-1}\sigma^i x\)
for \(r>0\) and the powers are dense. Let \(n\) be the order of \(\sigma\) acting on
\(A^{P_K}\) and choose \(b\) with \(\ell^b A=0\). The action factors through a finite tame quotient, so \(p\nmid n\).
The tame quotient of order \(n\ell^b\) therefore exists. Any \(x\in A^{P_K}\)
defines a cocycle on it, since the relation gives
\[
 \sum_{i=0}^{n\ell^b-1}\sigma^i x
      =\ell^b\sum_{i=0}^{n-1}\sigma^i x=0 .
\]
The values of coboundaries form \((\sigma-1)A^{P_K}\).

All groups in \eqref{edgefinite} are therefore finite.
Invariants commute with limits. The kernels and images of
\(\sigma-1\) at finite level also form towers of finite groups,
hence satisfy the Mittag--Leffler condition. Taking limits in the
two short exact sequences for the kernel and cokernel thus preserves
the displayed quotient. For \(E=K,\bar K\), \(Q(E)\)
is \(\ell\)-complete. This holds for free modules by \(K(1)\)-locality
and extends by exactness and retracts. Finiteness makes the Milnor \(\varprojlim^1\) terms vanish, so
\(\pi_j Q(E)=\varprojlim_r\pi_j Q_r(E)\).

\step{Inverting \(\ell\)}
On each \(\pi_j Q(\bar K)\), invariants commute with inversion.
If \(x/\ell^a\) is fixed, then all differences \(gx-x\) lie in
the finite torsion subgroup. A single power of \(\ell\) kills them
all, giving a fixed numerator after increasing the denominator.
Mapping spectra commute with inversion for a free rank-one source,
hence for perfect sources by exactness and retracts.
Thus with \(V_i=\pi_i\operatorname{map}_{\bar C}(\bar M,\bar N)\),
taking limits in \eqref{edgefinite} for \(j=0\) and inverting \(\ell\)
gives
\begin{equation}\label{edge}
 0\to V_1^{P_K}/(\sigma-1)V_1^{P_K}
   \to\operatorname{Hom}_{C_\eta}(M,N)\to V_0^{I_K}\to0 .
\end{equation}

\step{Retracts}
Every perfect \(C_\eta\)-module is a retract of a finite cell module.
Finite cell modules lift to \(A_K\) by induction on the attaching maps.
Indeed, once the endpoints lift, write the map as \(\ell^{-a}v\) with
\(v\) integral. Scaling the target by \(\ell^a\) identifies its cofibre
with that of \(v\) after inversion.

Naturality of \eqref{edge} for integral maps extends to fractions by
linearity. For idempotents \(e,e'\) on the source and target, take the
image of \(f\mapsto e'fe\) throughout. This exact direct summand is
\eqref{edge} for the retracts since invariants and the cokernel of
\(\sigma-1\) preserve finite sums.

By \eqref{geomhom} the right term is the space of equivariant
graded maps. If \(W(N)=0\), then \(\overline{\id_N}=0\) by
\eqref{geomhom}, so \(\bar N=0\). For \(M=N\) both \(V_0\) and
\(V_1\) vanish. Hence \eqref{edge} gives \(\id_N=0\).
\end{proof}

\subsection{The graph projectors}\label{liftmap}
\begin{proof}[Proof of Proposition~\ref{graphprop}]
Since \(\Spec(g)\circ\Spec(h)=\Spec(hg)\), we have
\(\gamma_g\gamma_h=\gamma_{hg}\). The same reversal occurs in the matrices, since \(g^{-1}h^{-1}=(hg)^{-1}\). Thus \(p_U\) averages
a right \(G\)-action and is idempotent. It splits in the homotopy
category of \(C\)-modules, which has coproducts \cite[Prop.~3.2]{BN}.
Its image \(P_U\) is perfect as a retract.

On the closed fibre every \(g\) fixes \(i:s=(D_s)_{\rm red}\hookrightarrow D_s\).
The graph acts by pushforward along \(g_s=\Spec(g)|_{D_s}\).
Since \((g_s)_*i_*=i_*\) and \(i_*\) is an equivalence on \(G\)-theory
by dévissage, this action on \(e_DCe_s\simeq\mathcal L\Gsp(D_s)\simeq B\)
is trivial. The averaging idempotent acts on the even part as
\(|G|^{-1}\sum_g \rho_U(g^{-1})\), with image \(U^G\).
The odd part vanishes. Thus \eqref{split} gives
\begin{equation}\label{premoved}
 [(P_U)_\eta]=[P_U]-\dim(U^G)[e_sC].
\end{equation}

Identify the embeddings \(L\hookrightarrow\bar K\) with \(G\). Then
\(W(e_DC_\eta)=(\Q[G],0)\). Inertia acts by left translation.
The graph of \(\Spec(g)\) sends \([h]\) to \([hg]\).
Thus the action averaged by \(p_U\) sends \([h]\otimes x\) to
\([hg]\otimes g^{-1}x\). Its invariants are precisely the sums
\(\sum_h[h]\otimes x_h\) with \(x_{hg}=g^{-1}x_h\). Evaluation at
\(1\) identifies this space with \(U\) in even degree,
\begin{equation}\label{image}
 W((P_U)_\eta)\xrightarrow{\ \sim\ } U,\qquad
             \sum_h [h]\otimes x_h\longmapsto x_1 .
\end{equation}
Indeed the inverse sends \(x\) to \(\sum_h[h]\otimes h^{-1}x\).
Left translation by \(a\) replaces \(x_1\) by \(x_{a^{-1}}=ax_1\),
proving equivariance.

Start with \(N=e_YC_\eta\), so \(W(N)_i=\pi_i\mathcal L\Ksp(Y_{\bar\eta})\).
By Lemma~\ref{geometric}, \(W(N)_i\) has a filtration with graded
pieces \(H^a(Y_{\bar\eta},\Q)\) for \(a\equiv i\bmod2\).
Every simple constituent therefore factors through \(G\).
If \(W(N)\ne0\), choose a simple subrepresentation in parity \(i\) and lift its
inclusion by \eqref{image} and Lemma~\ref{edgelemma}.
Take the cofibre in the upper row,
\[
 \begin{tikzcd}[column sep=1.8em,row sep=1.4em]
 & (P_U)_\eta[i]\ar[r]\ar[d,dashed,"W"'] &
 N\ar[r]\ar[d,dashed] & N'\ar[d,dashed]\\
 0\ar[r]&U[i]\ar[r,hook]& W(N)\ar[r,two heads]&W(N')\ar[r]&0 .
 \end{tikzcd}
\]
Here \(U[i]\) is concentrated in parity \(i\). By periodicity the
map is injective in every degree, so all connecting maps vanish.
This gives the exact lower row.

Each step gives \([N]=(-1)^i[(P_U)_\eta]+[N']\) and decreases
\(\dim W(N)\) by \(\dim U\). Replace \(N\) by \(N'\) and repeat.
When \(W(N)=0\), the remaining module vanishes by Lemma~\ref{edgelemma}.
By additivity of multiplicities along the filtration,
the signed count of \(U\) is \(n_U\). Thus
\[
 [e_Y C_\eta]=\sum_U n_U[(P_U)_\eta]
             \quad\text{in }\Ksp_0(\Perf(C_\eta)).
\]
Restrict scalars by Lemma~\ref{fiblemma} and substitute
\eqref{yremoved} and \eqref{premoved} to obtain \eqref{reduced}.
\end{proof}

\Needspace{7\baselineskip}
\section{A common period of the diagonal}\label{periods}

For open subschemes \(U,V\subset T\) put \(W=U\times_S V\).
Given \(u:\one_U\to\one_U[h]\), \(v:\one_V\to\one_V[h]\)
and \(H\in\Db(W)\), use the unit constraints to write
\[
 \begin{aligned}
 u\star H&:\ H\simeq\one_U\star H\longrightarrow(\one_U\star H)[h]\simeq H[h],\\
 H\star v&:\ H\simeq H\star\one_V\longrightarrow(H\star\one_V)[h]\simeq H[h].
 \end{aligned}
\]
On the diagonal in each convolution the outer projection is
the identity of \(W\). The projection formula therefore gives the unit constraints
on every smaller product open, even without properness. Powers use
graded composition, so \(u^2=u[h]\circ u\).

\begin{proposition}\label{period}
For some power \(m\) of \(p\) there is a morphism
\(t:\one_T\to\one_T[2m]\) with the following property.
For every \(H\in\Db(T^2)\), the maps \(t\star H\) and \(H\star t\)
have perfect cones and their difference is nilpotent in
\(\Ext_{T^2}^*(H,H)\).
\end{proposition}

For a closed point
\((x,y)\) of the classical closed fibre of \(W\), write \(k_{xy}\)
for its residue field regarded as a kernel. Since convolution
through \(s\) is tensor product over \(k\),
\begin{equation}\label{residue}
 k_{xy}\simeq k_{xs}\star k_{sy}.
\end{equation}
It will suffice to make the two actions agree on these residue
fields. We first compare each action with the one on \(s\).
Lemma~\ref{detect} passes from residue fields to arbitrary kernels.

\subsection{The self-intersection triangle}\label{local}
For \(X=D,Y\), flatness and properness imply that every component
dominates \(S\) and meets \(X_s\). The dimension formula gives each component dimension
\(n=1+\dim X_\eta\). This verifies condition \((\mathrm R(n))\)
of \cite[\S5.1]{KS}. At each point of \(X_s\),
\cite[Lem.~5.1.1]{KS} gives a chart
\(i:U=\Spec B_U\hookrightarrow P=\Spec A\) with \(B_U=A/(F)\),
where \(P\) is smooth over \(S\) and \(F\) is a nonzerodivisor.
These opens cover \(X\), since the image of their closed complement
is closed and misses \(s\). For \(s\hookrightarrow S\) take \(F=\pi\).

Write \(E_i\) for the pushforward of \(\OO_{U\times_P U}\) to \(U^2\).
Since \(U\times_P U=U^2\times_{P^2} P\) in derived schemes,
base change gives \(E_i\simeq L(i\times i)^*\one_P\), perfect
because \(\Delta_P\) is regular.
To compute cohomology, forget the first \(B_U\)-action and
resolve the first factor over \(A\). As a complex of right
\(B_U\)-modules we obtain
\[
 B_U\rt_A B_U\simeq[A\xrightarrow{F} A]\otimes_A B_U
                  =[B_U\xrightarrow{0}B_U].
\]
The two \(A\)-actions agree on Tor. Since \(A\to B_U\) is
surjective, the two \(B_U\)-actions coincide on cohomology. Thus
\[
 \cH^0 E_i=\one_U,\qquad
 \cH^{-1}E_i=\Delta_{U*}\bigl((F)/(F^2)\bigr).
\]
Trivializing the conormal line by \(F\bmod F^2\) gives the
canonical truncation triangle
\begin{equation}\label{self}
 \one_U[1]\longrightarrow E_i\longrightarrow\one_U
       \xrightarrow{u_F}\one_U[2].
\end{equation}

This calculation with one action does not imply a splitting in \(\Db(U^2)\).
For \(U=s\) we have \(E_i=\OO_{s^2}\). A nonzero
\(\epsilon\in\cH^{-1}(\OO_{s^2})\) sends \(1\) to \(\epsilon\) on
\(\cH^*(E_i)\), but acts by zero on \(\cH^*(k\oplus k[1])\).

To compute the sign under transposition, resolve both factors,
with \(de_1=de_2=F\).
The cycle \(e_1-e_2\) maps to \(e_1\) under augmentation of
the second factor, so represents our chosen generator.
Transposition \(\tau_U\) negates this cycle
and fixes \(\cH^0\). Naturality of the truncation triangle gives
\begin{equation}\label{flip}
 \tau_U^*u_F=-u_F .
\end{equation}

\step{The action on a kernel}
Put \(j=i\times\id_V:W\to P\times_S V\).
Convolution of \eqref{self} with \(H\) gives
\begin{equation}\label{action}
 H[1]\longrightarrow Lj^*j_*H\longrightarrow H
                  \xrightarrow{u_F\star H}H[2].
\end{equation}
Indeed on an affine of \(V\) the middle term is
\[
 (B_U\rt_A B_U)\rt_{B_U}H\simeq B_U\rt_A H\simeq Lj^*j_*H
\]
with the \(V\)-action unchanged. The immersion \(j\) is finite, so \(j_*H\) is bounded coherent.
Since \(V\) is regular and \(P\times_S V\) is smooth over \(V\),
the latter scheme is regular. Hence \(j_*H\) is perfect, and rotation gives
\[
 \cone\bigl(u_F\star H\bigr)\simeq (Lj^*j_*H)[1]\in\Perf(W).
\]
Transposition and \eqref{flip} give the same conclusion for the
right action. We next compare these operators for different
choices of local equation.

\subsection{The conormal map at a point}\label{points}
Put \(u_s=u_\pi\). For a chart \(U\) of \(D\) or \(Y\) and \(x\in U_s(k)\),
smoothness and completeness give a lift \(\tilde x:S\to P\).
Write \(\tilde x^*F=\pi c_x\). The square on the left induces the
map of Koszul resolutions on the right,
\[
 \begin{tikzcd}[column sep=2em,row sep=1.6em]
 s\ar[r,"x"]\ar[d,hook]&U\ar[d,hook,"i"]\\
 S\ar[r,"\tilde x"']&P
 \end{tikzcd}
 \qquad\qquad
 \begin{tikzcd}[column sep=3.2em,row sep=1.6em]
 A e_F\ar[r,"F"]\ar[d,"{e_F\mapsto c_xe_\pi}"']&
 A\ar[d,"\tilde x^*"]\\
 R e_\pi\ar[r,"\pi"']&R .
 \end{tikzcd}
\]
The commutative square gives a map \(s\times_S s\to U\times_P s\)
over \(U\times_S s\). On functions this is the map
\[
 B_U\rt_A k\longrightarrow k\rt_R k
 \quad\text{of } B_U\rt_R k\text{-modules}
\]
induced by \(x^*:B_U\to k\), \(\tilde x^*:A\to R\) and \(\id_k\).
To compute it on cohomology we may forget the module structure.
Tensoring the resolutions with \(k\) kills both differentials.
The induced maps in degrees \(-1,0\) are therefore multiplication
by \(\bar c_x\) and the identity, respectively.

Convolving \eqref{self} on the right with \(k_{xs}\) gives the upper
row below. Its middle term is
\((B_U\rt_A B_U)\rt_{B_U}k\simeq B_U\rt_A k\).
Convolving the triangle for \(s\) on the left with \(k_{xs}\) gives
the lower row. In both cases the outer terms before the connecting
map are \(k_{xs}[1]\) and \(k_{xs}\). Thus both rows are truncation
triangles, with generators in degree \(-1\) given by \(e_F,e_\pi\).
Naturality of truncation gives
\[
\begin{tikzcd}[column sep=2.5em,row sep=2em]
 k_{xs}[1]\ar[r]\ar[d,"\bar c_x"']&
 \OO_{U\times_P s}\ar[r]\ar[d]&
 k_{xs}\ar[r,"u_F\star k_{xs}"]\ar[d,equal]& k_{xs}[2]\ar[d,"\bar c_x"]\\
 k_{xs}[1]\ar[r]&\OO_{s\times_S s}\ar[r]&
 k_{xs}\ar[r,"k_{xs}\star u_s"']& k_{xs}[2].
 \end{tikzcd}
\]
The last square gives the first equality below. Transposition
reverses convolution and changes both signs by \eqref{flip}, giving
the second.
\begin{equation}\label{atpoint}
 \begin{aligned}
 k_{xs}\star u_s&=\bar c_x\,(u_F\star k_{xs}),\\
 u_s\star k_{sx}&=\bar c_x\,(k_{sx}\star u_F).
 \end{aligned}
\end{equation}

\subsection{Normalization by Frobenius}\label{normalize}
We need one coefficient on \(U\) for all the comparisons
\eqref{atpoint}. We will choose the lifts so that
\(\bar c_x^p=b(x)\) for a single \(b\in A\).

Put \(R_2=R/\pi^2\). We first lift Frobenius on \(k\) to an
automorphism \(\varphi\) of \(R_2\) fixing \(\pi\).
If \(\pi=p\), use Witt vector Frobenius on \(R=W(k)\)
\cite[Ch.~II]{Serre}. Otherwise \(p\in(\pi^2)\). In this case
Frobenius on \(R_2\) kills \((\pi)\), so
\(a\mapsto\widetilde{a^{1/p}}^{\,p}\) is a ring section of \(R_2\to k\).
It gives coordinates
\(R_2=k[\pi]/(\pi^2)\) with \(\varphi(a+b\pi)=a^p+b^p\pi\).

Give \(A/\pi^2\) its \(R\)-algebra structure via \(\varphi\).
Formal smoothness lifts \(a\mapsto\bar a^p\) to
\(\varphi_A:A\to A/\pi^2\). Write
\begin{equation}\label{lift}
 \varphi_A(F)=F^p+\pi b\pmod{\pi^2}.
\end{equation}
For any lift \(z:\Spec R_2\to P\) of \(x\), define \(\tilde x_2^*\)
by the commutative square
\[
 \begin{tikzcd}[column sep=3.4em,row sep=1.6em]
 A\ar[r,"\varphi_A"]\ar[d,"{\tilde x_2^*}"']&
 A/\pi^2\ar[d,"z^*"]\\
 R_2\ar[r,"\varphi"']&R_2 .
 \end{tikzcd}
\]
Indeed \(\varphi^{-1}z^*\varphi_A\) is an \(R\)-algebra map reducing to
\(x^*\), since \(\bar\varphi^{-1}(x^*(a)^p)=x^*(a)\).
Extend \(\tilde x_2\) to \(\tilde x:S\to P\) by smoothness and
completeness. As \(z^*(F)\in(\pi)\), \eqref{lift} gives in \(R_2\)
\[
 \begin{aligned}
 \pi\bar c_x^{\,p}
    &=\varphi(\tilde x_2^*F)=z^*\varphi_A(F)\\
    &=z^*(F)^p+\pi z^*(b)=\pi b(x).
 \end{aligned}
\]
Identifying \(k\) with \((\pi)/(\pi^2)\) by multiplication by \(\pi\)
gives \(\bar c_x^p=b(x)\).

\step{The normalized operators}
Set \(t_U=(b\bmod F)\,u_F^p\) and \(t_s=u_s^p\).
The scalar \(b\) acts on \(k_{xs}\) and \(k_{sx}\) by
\(b(x)=\bar c_x^p\). Taking \(p\)-th powers in \eqref{atpoint} gives
\begin{equation}\label{normalized}
 \begin{aligned}
 k_{xs}\star t_s&=\bar c_x^p\,(u_F\star k_{xs})^p=t_U\star k_{xs},\\
 t_s\star k_{sx}&=\bar c_x^p\,(k_{sx}\star u_F)^p=k_{sx}\star t_U .
 \end{aligned}
\end{equation}
For \(U=s\) these identities are the unit constraints.

On \(D(b)\), the actions of \(t_U\) have perfect cones by
\eqref{action}, since maps with perfect cone are closed under
composition. At a closed point \(x\in V(b)\) of the special
fibre, \(\bar c_x=0\), so \(\tilde x_2\) factors through \(U\).
The induced map \(\OO_{U,x}\to R_2\) kills \(\mathfrak m_x^2\)
and preserves the nonzero class of \(\pi\). Thus
\[
 \pi\notin\mathfrak m_x^2
 \quad\Longrightarrow\quad
 \OO_{U_s,x}=\OO_{U,x}/(\pi)\text{ is regular},
\]
since \(\pi\) extends to a regular system of parameters in \(\OO_{U,x}\). Flatness and perfection of \(k\)
give smoothness at \(x\). The non-smooth locus lies in \(U_s\) since \(U_\eta\) is smooth.
Its intersection with \(V(b)\) is closed of finite type over \(k\)
and has no closed points, hence is empty. On the smooth locus \(U\times_S V\)
is regular by smoothness over \(V\). This proves perfectness
everywhere, including the chart \(s\) by \eqref{action}.

\Needspace{6\baselineskip}
\subsection{Detection at closed points}\label{nil}

\begin{lemma}\label{detect}
On \(\Db(W)\) let \(a,b:\id\to[d]\), with \(d>0\) even,
each be of the form \(u\star(-)\) or \(({-})\star v\).
If \(a(k_{xy})=b(k_{xy})\) for every closed point \((x,y)\)
over \(s\), then \(a(H)-b(H)\) is nilpotent for each \(H\in\Db(W)\).
\end{lemma}

\Needspace{6\baselineskip}
\begin{proof}
Put \(z=a-b\). For \(\alpha:H\to N[j]\), naturality gives
\begin{equation}\label{center}
 z(N)[j]\alpha=\alpha[d]z(H)
\end{equation}
since the degree \(d\) is even. Thus \(z\) acts on \(\Ext_W^*(H,N)\)
by either precomposition or postcomposition. Since \(z^n\id_H=z(H)^n\), we have
\[
 z(H)\ \text{nilpotent}\quad\Longleftrightarrow\quad
 \id_H=0\ \text{in }\Ext_W^*(H,H)[1/z].
\]

\step{Finite generation}
We may cover \(U,V\) by affine charts of \S\ref{local}
by shrinking the ambient smooth schemes to principal opens.
First work on one product of charts. Put
\(A_0=H^0(W,\OO_W)\) and \(M^j(N)=\Ext_W^j(H,N)\).
Applying \(\RH_W(-,N)\) to \eqref{action}, with middle term \(E\)
and \(u=u_F\star H\), gives
\[
 \Ext_W^{j+1}(E,N)\longrightarrow M^j(N)
    \xrightarrow{\ u\ } M^{j+2}(N)\longrightarrow\Ext_W^{j+2}(E,N).
\]
Since \(E\) is perfect and \(N\) is bounded, \(u\) is an isomorphism
for \(j\gg0\). The groups \(M^j(N)\) vanish for \(j\ll0\) and
are finite over \(A_0\) in each degree. To see finiteness, fix
\(j\) and take \(c\) with \(N[j],N[j+1]\in D^{>c}\).
Starting with \(P=0\), form \(Q=\operatorname{cofib}(P\to H)\).
If its highest nonzero cohomology is in degree \(a>c\), choose
\(F=\OO_W[-a]^{\oplus r}\to Q\) surjective on \(\cH^a\) by
coherence and affineness. Replace \(P\) by \(H\times_Q F\).
This is an extension of \(F\) by \(P\), hence perfect. The new
cofibre is \(\operatorname{cofib}(F\to Q)\in D^{\le a-1}\).
Each step lowers the top degree. After finitely many steps
\(Q\in D^{\le c}\), so the triangle \(P\to H\to Q\) gives
\[
 \underbrace{\operatorname{Hom}(Q,N[j])}_{0}\longrightarrow
 M^j(N)\longrightarrow\Ext^j_W(P,N)\longrightarrow
 \underbrace{\operatorname{Hom}(Q,N[j+1])}_{0}.
\]
The group for \(P\) is finite over \(A_0\) since \(W\) is affine and
\(P^\vee\rt N\) is bounded coherent.
Hence finitely many degrees generate \(M^*(N)\) over \(A_0[u]\).
Taking \(\alpha=u\) in \eqref{center} shows that \(u,z\) commute.
Consequently
\(M^*(N)[1/z]\) is finite over \(A_0[u,z,z^{-1}]\).

\step{Reduction to a residue field}
Suppose \(\id_H\) survives after inverting \(z\). Choose a maximal
ideal \(\mathfrak n\) in the support of \(M^*(H)[1/z]\), forgetting
the grading. For each \(N\) put
\(M_{\mathfrak n}(N)=\bigl(M^*(N)[1/z]\bigr)_{\mathfrak n}\).
In particular \(M_{\mathfrak n}(H)\ne0\).

The same approximation computes \(M^j(H)\) after inverting \(\pi\),
because localization is flat and commutes with Hom from a perfect complex. Since \(W_\eta\) is regular and affine, we get
\[
 M^j(H)[1/\pi]\simeq
 \Ext^j_{W_\eta}(H_\eta,H_\eta)=0\qquad(j\gg0).
\]
As \(z\) raises degree, \(M^*(H)[1/z,1/\pi]=0\), so
\(\pi\in\mathfrak n\). The ring \((A_0/\pi)[u,z,z^{-1}]\) is of
finite type over \(k\). By the Nullstellensatz,
\(\mathfrak n\cap A_0=(g_1,\ldots,g_c)\) defines a closed point \((x,y)\).

Set \(N_0=H\) and successively take the cones
\[
 N_{i-1}\xrightarrow{g_i}N_{i-1}\longrightarrow N_i
                       \longrightarrow N_{i-1}[1].
\]
The connecting maps commute with precomposition by \(u,z\)
since their degrees are even. Thus we may sum over the degrees
and localize the long exact sequence to obtain an injection
\[
 M_{\mathfrak n}(N_{i-1})/g_iM_{\mathfrak n}(N_{i-1})
            \lhook\joinrel\longrightarrow M_{\mathfrak n}(N_i).
\]
Since \(g_i\in\mathfrak n\), Nakayama's lemma makes the source
nonzero whenever \(M_{\mathfrak n}(N_{i-1})\ne0\).
Induction gives \(M_{\mathfrak n}(N_c)\ne0\).

On the other hand, multiplication by \(g_i\) is invertible off
\(V(g_i)\), so
\(\operatorname{Supp}N_i\subseteq\operatorname{Supp}N_{i-1}\cap V(g_i)\).
Thus \(N_c\) is supported at \((x,y)\).
Its cohomology sheaves have finite length, so truncation and
composition series give \(N_c\in\thick(k_{xy})\).
For \(\alpha:H\to k_{xy}[j]\), \eqref{center} gives
\(\alpha[d]z(H)=z(k_{xy})[j]\alpha=0\).
Thus \(M_{\mathfrak n}(k_{xy})=0\). The long exact sequence and closure under
retracts force \(M_{\mathfrak n}(N_c)=0\), a contradiction.

\step{Passage to \(W\)}
Precomposition by the even class \(z(H)\) makes the Mayer--Vietoris
sequence for \(\Ext^*(H,H)\) linear over the polynomial ring in \(z\).
For \(W=W_1\cup W_2\), invert \(z\) in the exact segment
\[
 \Ext^{*-1}_{W_1\cap W_2}(H,H)\longrightarrow
 \Ext^*_W(H,H)\longrightarrow
 \bigoplus_{i=1}^2\Ext^*_{W_i}(H,H).
\]
If \(z(H)\) is nilpotent on each open, it is also nilpotent on
their intersection. Both outer terms vanish after localization,
so the middle term does as well. Thus some power of \(z\) kills
\(\id_H\). Induct on a finite affine product cover.

\end{proof}

\subsection{Gluing the local periods}\label{glue}
\begin{proof}[Proof of Proposition~\ref{period}]
Suppose that on a union \(W\) of charts we have a morphism \(u\)
restricting to \(t_U^n\) on every chart already used, for a
common power \(n\) of \(p\). Start with one chart and \(n=1\).
For a new chart \(V\) set \(v=t_V^n\) and \(A=W\cap V\).

\step{Comparison on the overlap}
Restrict \(u,v\) to \(A\). For \(x\in A_s(k)\) choose an old chart containing \(x\).
The comparison \eqref{normalized} at \(x\) may be checked there
by excision, since the internal Hom of \(k_{xs}\) with itself is
supported at that point. For each closed pair over \(s\) in \(A^2\),
\eqref{residue} therefore gives
\[
 \begin{aligned}
 u\star k_{xy}
  &=(u\star k_{xs})\star k_{sy}\\
  &=k_{xs}\star t_s^n\star k_{sy}
   =v\star k_{xy}.
 \end{aligned}
\]
On \(\one_A\) their left actions are \(u,v\) themselves.
Naturality of \(u\star(-)\) for \(v\) gives \(uv=vu\) since both
degrees are even.
Since \(k_{xy}\) is pushed forward from the residue field,
\(p\,\id_{k_{xy}}=0\). Hence
\[
 (u-v)\star k_{xy}=0,\qquad (p v)\star k_{xy}=0.
\]
Apply Lemma~\ref{detect} to left convolution by \(u-v\) and by \(pv\),
each compared with zero, and take \(H=\one_A\). Thus \(u-v\) and \(pv\) are nilpotent in
\(\Ext^*_{A^2}(\one_A,\one_A)\).

\step{Equality after taking powers}
In the commutative subring generated by \(u,v\) let
\(\mathfrak a=(u-v,p v)\).
This ideal is nilpotent. Indeed, if \(y_i^{N_i}=0\) for finitely
many commuting generators, every monomial of degree
\(1+\sum_i(N_i-1)\) contains one of these powers.

For \(q=p^r\), factoring the difference of \(p\)-th powers gives
\[
 u^{pq}-v^{pq}
 =(u^q-v^q)\sum_{j=0}^{p-1} u^{q(p-1-j)}v^{qj}.
\]
Modulo \(u-v\) the sum is \(p v^{q(p-1)}\), which belongs
to \(\mathfrak a\) since \(q(p-1)\ge1\). Starting with
\(u-v\in\mathfrak a\), induction gives
\(u^{p^r}-v^{p^r}\in\mathfrak a^{r+1}\).
Choose \(r\) with \(\mathfrak a^{r+1}=0\) and put \(q=p^r\).

\step{Gluing}
Put \(d=2pnq\). For any open \(U\subset T\) write \(E^d(U)=\Ext^d_{U^2}(\one_U,\one_U)\).
Since \(W^2\cup V^2\) contains the diagonal of \(W\cup V\),
excision for the internal Hom and Mayer--Vietoris give
\[
 \begin{array}{@{}ccccc@{}}
 E^d(W\cup V)&\longrightarrow&E^d(W)\oplus E^d(V)&
   \xrightarrow{\ \mathrm{res}_1-\mathrm{res}_2\ }&E^d(A)\\[2pt]
 &&(u^q,v^q)&\longmapsto&0 .
 \end{array}
\]
Exactness supplies a lift of \((u^q,v^q)\). On each old chart it
restricts to \((t_U^n)^q=t_U^{nq}\), and on \(V\) to \(t_V^{nq}\).
Replace \(n\) by \(nq\) and continue over a finite cover.
The resulting \(t\) has degree \(2m\) with \(m=pn\) for the final
\(n\). On each product of charts both actions have perfect cones by
\S\ref{normalize}, since the property is preserved by composition.
Perfection is local, so the cones are perfect on \(T^2\).

Finally apply \eqref{normalized} at both ends of \eqref{residue},
\[
 \begin{aligned}
 t\star k_{xy}
  &=(t\star k_{xs})\star k_{sy}\\
  &=k_{xs}\star u_s^m\star k_{sy}\\
  &=k_{xs}\star(k_{sy}\star t)=k_{xy}\star t .
 \end{aligned}
\]
Lemma~\ref{detect} applied to \(t\star(-)\) and \(({-})\star t\)
proves the required nilpotence.
\end{proof}

\Needspace{7\baselineskip}
\section{Taking the trace}\label{boundary}

Put \(h=2m\) and choose a representative \(t:\one_T\to\one_T[h]\)
of the class in Proposition~\ref{period}.
We first count one period of the diagonal pullback. To evaluate
\eqref{reduced} we then extend this count along the Dennis trace.

\subsection{The index with support}\label{index}
For a polynomial \(R\)-algebra \(A\) in finitely many variables
(including \(A=R\)), put \(A_\eta=A[1/\pi]\). Define
\(\Ksp_s(A)=\fib\bigl(\Ksp(A)\longrightarrow \Ksp(A_\eta)\bigr)\).
Pushforward and scalar extension give
\(\Ksp(k)\xrightarrow{\sim}\Ksp_s(R)\xrightarrow{\sim}\Ksp_s(A)\).
Both maps are \(\Ksp(S)\)-linear by the projection formula and
associativity of scalar extension. The first is localization for
\(s\subset S\). The second follows
naturally in \(A\) by taking fibres of the homotopy invariance
equivalences over the regular rings \(R,K\)
\cite[Ths.~3.5, 3.9, Cor.~3.18]{KhanG}.

A point of \(\Omega^\infty\Ksp_s(A)\) is a \(K\)-theory point over \(A\)
with a path from its restriction to zero. We write \([U]\) for the point
defined by a perfect complex or its class on \(\pi_0\).
For a map \(f:U\to V\) of perfect complexes let
\(\lambda_f:[\fib f]\simeq[U]-[V]\) be the additivity path.
Iterating \(Q\to0\to Q[1]\) gives \(s_h(Q):[Q[h]]\simeq[Q]\)
since \(h\) is even. For \(g:U\to V[h]\) and \(v:U\to V\)
denote by \(\lambda(g,v)\) the path
\begin{equation}\label{null}
 [\fib g]\xrightarrow{\lambda_g}[U]-[V[h]]
 \xrightarrow{1-s_h(V)}[U]-[V]
 \xrightarrow{\lambda_v^{-1}}[\fib v].
\end{equation}
For exact \(R\)-linear functors these paths arise from homotopies
of \(\Ksp(S)\)-module maps, natural under extension of scalars.
Indeed, on the category of cofibre sequences of perfect complexes the outer terms
induce an equivalence on \(K\)-theory \cite[Th.~7.4(4), Def.~10.1]{Ba}.
Here \(\Omega^\infty\) detects equivalences of connective spectra.
Both the projection to the outer terms and its section
\[
 (U,V)\longmapsto (U\longrightarrow U\oplus V\longrightarrow V)
\]
are \(R\)-linear and commute with base change. Thus the section is
an inverse in the functor category of diagrams of \(\Ksp(S)\)-modules.
Evaluation at the middle term gives the homotopy to addition.
Applying it to the fibre sequences in \eqref{null} gives the indicated
paths, including \(s_h\) by iteration.

Let \(D^-_{\rm coh}(A)\) denote the bounded above complexes with
coherent cohomology. Pull its arrow category back along
\(P\mapsto(P,P[h])\). Let \(\mathcal P(A)\) be the full subcategory
of pairs \((P,\theta:P\to P[h])\) with \(P_\eta=P\rt_A A_\eta\)
perfect over \(A_\eta\) and \(\fib\theta\) perfect over \(A\). These conditions are preserved by shifts, cofibres, retracts,
tensoring by \(\Perf(S)\) and derived base change. Over \(A_\eta\) the path
\(\lambda(\theta_\eta,\id_{P_\eta})\) ends at zero.
Formation of fibres and restriction to \(A_\eta\) are \(R\)-linear.
The universal property of the fibre in \(\Ksp(S)\)-modules gives
\[
 \operatorname{ind}_A=
 \bigl(\Ksp(\fib),\lambda(\theta_\eta,\id_{P_\eta})\bigr):
 \Ksp(\mathcal P(A))\longrightarrow \Ksp_s(A).
\]

\subsection{One period on the diagonal}\label{cut}
For \(X=s,D,Y,T\) and \(M\in\Db(X^2)\), write \(t\) also for its restriction to \(X^2\). Put
\[
 A_X=L\Delta_X^*M,\qquad P=\Tr_X(M)=\RG(X,A_X).
\]
Both complexes are bounded above and pseudo-coherent by pullback
and proper direct image. Pullback also preserves perfect complexes,
so \(t_M=L\Delta_X^*(t\star M):A_X\to A_X[h]\) has perfect fibre.
Since \(\Delta_{X_\eta}\) is a regular immersion, \((A_X)_\eta\)
is bounded. Thus for \(b\ll0\), \(t_M\) induces isomorphisms in
degrees \(\le b\) and \((\tau_{\le b+h}A_X)_\eta=0\).

Write \(P_{\le j}=\RG(X,\tau_{\le j}A_X)\) and similarly for \(P_{>j}\).
Denote the projections by \(P\xrightarrow a P_{>b}\xrightarrow v P_{>b+h}\).
Taking sections of the truncation triangles gives
\begin{equation}\label{square}
 \begin{tikzcd}[column sep=large,row sep=1.65em]
 P_{\le b}\ar[r]\ar[d,"\sim"']&P\ar[r,"a"]\ar[d,"{\theta=\RG(X,t_M)}"']&P_{>b}\ar[d,"g"]\\
 (P_{\le b+h})[h]\ar[r]&P[h]\ar[r,"{(va)[h]}"']&P_{>b+h}[h].
 \end{tikzcd}
\end{equation}
The left vertical map identifies the horizontal fibres by the choice
of \(b\), so the right square is cartesian. Properness of \(X/S\) and regularity of \(R\) make \(P_{>b}\) and \(P_{>b+h}\) perfect.
Flat base change and \((\tau_{\le b+h}A_X)_\eta=0\) make both
\(a_\eta\) and \(v_\eta\) equivalences. Taking vertical fibres in the
square and then the fibre of the truncation map \(v\), we obtain
\[
 \begin{aligned}
 \fib\theta&\simeq\fib g\in\Perf(R),\\
 \fib v&\simeq\RG(X,\tau_{(b,b+h]}A_X)\in\Perf_s(R).
 \end{aligned}
\]
Here \(\Perf_s(R)\) denotes the perfect complexes supported on \(s\).
Forgetting support kills \([k]\) in \(\Ksp_0(R)\) by the resolution
\(R\xrightarrow{\pi}R\), although \(k\) has length one.

Apply \eqref{null} over \(R\) to \(g,v\) in \eqref{square}.
The following diagram is over \(K\), with subscripts \(\eta\)
suppressed. Its lower path is defined over \(R\).
\[
\begin{tikzcd}[column sep=3.7em,row sep=2.4em]
 {[\fib\theta]}\ar[r,"\lambda_\theta"]\ar[d,"\sim"']&
 {[P]-[P[h]]}\ar[r,"{1-s_h(P)}"]\ar[d,"{a,\,(va)[h]}"']&
 {[P]-[P]}\ar[r,"{\lambda_{\id_P}^{-1}}"]\ar[d,"{a,\,va}"]&
 0\ar[d,"\sim"]\\
 {[\fib g]}\ar[r,"\lambda_g"']&
 {[P_{>b}]-[P_{>b+h}[h]]}\ar[r,"{1-s_h(P_{>b+h})}"']&
 {[P_{>b}]-[P_{>b+h}]}\ar[r,"{\lambda_v^{-1}}"']&
 {[\fib v]} .
\end{tikzcd}
\]
The first square uses \((a,(va)[h]):\theta\to g\), the second
naturality of \(s_h\) for \(va\), and the third
\((a,va):\id_P\to v\). The restricted lower path followed by
\([(\fib v)_\eta]\simeq0\) is therefore homotopic to the defining
null-homotopy. This proves equality in \(\pi_0\Ksp_s(R)\).

Filtering the period by its supported pieces
\(\cH^q A_X[-q]\) and applying derived sections gives
\begin{equation}\label{count}
 \begin{aligned}
 \operatorname{ind}_R(P,\theta)
   &=[\fib v]=[\RG(X,\tau_{(b,b+h]}A_X)]\\
   &=\sum_{b<q\le b+h}(-1)^q[\RG(X,\cH^q A_X)] .
 \end{aligned}
\end{equation}

\subsection{Values on the diagonal and the graphs}\label{values}
Functoriality of convolution in both variables makes
\(t\star(-):\id\to[h]\) an \(R\)-linear natural transformation.
Thus diagonal pullback and derived sections give the exact \(R\)-linear
functor \(M\mapsto(\Tr_T(M),\RG(T,t_M))\) to \(\mathcal P(R)\)
by \S\ref{cut}. Applying \(K\)-theory and the index gives \(\Ksp(S)\)-linear maps
\[
 \Gsp(T^2)\longrightarrow \Ksp(\mathcal P(R))
   \xrightarrow{\operatorname{ind}_R}\Ksp_s(R)\xleftarrow{\sim}\Ksp(k).
\]
Apply \(\mathcal L\), take \(\pi_0\) and divide by \(m\). Since
\(\pi_0B=\Q\), this defines a \(\Q\)-linear map \(\delta:\pi_0C\to\Q\).

\step{The alternating sum}
For \(M\) extended by zero from \(X^2\) only \(X\) contributes.
Put \(\mathcal T_j(M)=\cH^{-j}L\Delta_X^*M\). For a sheaf
\(\mathcal F\) supported over \(s\) write
\(\chi_R(\mathcal F)=\sum_i(-1)^i\length_R H^i(X,\mathcal F)\).
Dévissage sends \([k]\) to \(1\), hence a finite length module
to its length. Taking \(b=-2(n+m)\), \(n\gg0\), in \eqref{count}
gives \(2n\le -q<2(n+m)\), whence
\begin{equation}\label{euler}
 m\delta([M])=\sum_{r=n}^{n+m-1}
   \bigl(\chi_R(\mathcal T_{2r}(M))-\chi_R(\mathcal T_{2r+1}(M))\bigr).
\end{equation}

\step{The closed point}
For \(s\) the middle term of \eqref{self} is \(\OO_{s^2}\).
With \(A_s=L\Delta_s^*\one_s\), pullback gives
\[
 A_s[1]\longrightarrow k\longrightarrow A_s\longrightarrow A_s[2].
\]
The map \(k\to A_s\) induces the identity in degree zero
by ordinary pullback. Exactness gives
\(0\to\cH^{-1}A_s\to\cH^1 A_s=0\), since \(A_s\) is nonpositive.
For \(j\le-2\) the adjacent groups \(\cH^j k,\cH^{j+1}k\) vanish,
so \(\cH^j A_s\simeq\cH^{j+2}A_s\).
Each pair in \eqref{euler} contributes \(1-0\), giving \(\delta(e_s)=1\).

\step{The diagonal and the graphs}
Take \((X,W)=(Y,\Delta_Y)\) or \((D,\Gamma_g)\) and \(M=\OO_W\).
Here the intersection \(\Delta_X\cap W\) is scheme-theoretic.
Write \(a:(\Delta_X\cap W)_s\hookrightarrow X_s\) for the inclusion.
Applying the projection formula to \(\Delta_{X*}L\Delta_X^*M\) gives
\[
 \Delta_{X*}\mathcal T_j(M)=
   \mathcal{T}\!or^{\OO_{X^2}}_j(\OO_{\Delta_X},\OO_W).
\]
Apply \cite[Th.~3.2.1(1)]{KS} to \(\pr_2:X^2\to X\), locally a
hypersurface by flat base change. The diagonal is flat over \(X\), and \(M\) is in degree zero.
Thus the Tor-dimension and upper cohomological bounds in that
theorem are both zero, giving \(q_0=1+\dim X_\eta\).
For \(j\gg0\) the Tor sheaves are supported over \(s\) since
\(X_\eta\) is smooth.

Let \(i:Z\hookrightarrow X\) be the closed subscheme defined by
\(\operatorname{Ann}\Omega^{1+\dim X_\eta}_{X/S}\).
By \cite[Cor.~5.1.2]{KS}, \(L_{X/S}\simeq\Omega^1_{X/S}\).
Base change along the flat map \(X\to S\) gives
\(L_{X^2/X}\simeq\pr_1^*L_{X/S}\) for the second projection.
Thus the line bundle in the theorem is pulled back from
\(L_Z=L_1i^*\Omega^1_{X/S}\). By \cite[Lem.~5.1.3(3)]{KS},
tensoring with it is the identity on
\(\Gsp_0(Z\times_X(\Delta_X\cap W))\), with the ordinary fibre product.
Consequently the quotient by \(1-[L_Z]\) leaves this group unchanged.

Write \([-]_s\) for dévissage to \(X_s\).
For \(r\gg0\), \cite[Def.~5.1.5]{KS} gives in \(\Gsp_0(X_s)\)
\[
 [\mathcal T_{2r}(M)]_s-[\mathcal T_{2r+1}(M)]_s
      =a_*[[X,W]]_{X^2}.
\]
For \(f_X:X_s\to s\) the finite \(\pi\)-adic filtration gives
\[
 \chi_R(\mathcal F)=\sum_i\chi_k(\pi^i\mathcal F/\pi^{i+1}\mathcal F)
                  =f_{X*}[\mathcal F]_s ,
\]
since on each graded piece the cohomology groups have length
equal to their \(k\)-dimension. Thus all \(m\) terms in \eqref{euler} agree.
Dividing by \(m\) gives
\(\delta([\OO_W])=(f_X a)_*[[X,W]]_{X^2}\).
For \(Y\) the dimension filtration drops from \(d+1\) to zero
\cite[(5.1.5.4)]{KS}, so pushforward takes the degree.
By \cite[(5.1.5.6), Lem.~6.1.1(2)]{KS} we obtain
\[
 \begin{aligned}
 \delta(e_Y)&=\deg(\Delta_Y,\Delta_Y)_S=I_{Y/S},\\
 \delta(\gamma_g)&=-a_G(g).
 \end{aligned}
\]
For \(g\ne1\) the sign also follows from the fixed locus.
If \(\alpha\) is a uniformizer of \(L\), then \(\OO_L=R[\alpha]\),
so the fixed locus has length \(v_L(g(\alpha)-\alpha)=-a_G(g)\).

\Needspace{8\baselineskip}
\subsection{Convolution around a cycle}\label{cyclic}
Let \(\mathcal I=\Delta_{\rm inj}^{\op}\). Write \(J\to I\) for
the face retaining a nonempty subset \(I\) of \(J=[b]\).
For \(H=(H_i)_{i\in J}\) in \(\mathcal D^J\) the formula
\begin{equation}\label{cycle}
 \Tr_J(H)=\RG\biggl(T^J,\;\bigotimes_{i\in J}^{\mathbf L}
                         H_i(x_i,x_{i-1})\biggr)
\end{equation}
uses pullback along the indicated coordinates, with indices read cyclically. It is exact and
\(R\)-linear in each kernel by \S\ref{pair}, hence defines an exact
\(R\)-linear functor on \(\mathcal D^{\otimes_R J}\). In particular \(\Tr_{[0]}=\Tr_T\).

Let \(d_{JI}\) convolve the paths from each retained vertex to its predecessor.
Deleting \(i<b\) gives \(H_iH_{i+1}=H_{i+1}\star H_i\), and deleting
\(b>0\) puts \(H_bH_0=H_0\star H_b\) first. These are the cyclic bar faces.

Let \(E_J\) be the disjoint union of the two ends of every edge. Form \(V_{JI}\)
by identifying the two ends at each omitted vertex. Contraction and
closure are represented by the successive spans
\[
 T^{E_J}\longleftarrow T^{V_{JI}}\longrightarrow T^{E_I}
               \longleftarrow T^I\longrightarrow S .
\]
The exposed ends give an injection \(E_I\hookrightarrow V_{JI}\),
even for \(|I|=1\). Thus the following pushouts for \(\varnothing\ne I'\subset I\)
are homotopy pushouts of spaces,
\[
 V_{JI}\amalg_{E_I}V_{II'}\simeq V_{JI'},\qquad
 V_{JI}\amalg_{E_I}I\simeq J .
\]
Taking powers of \(T\) turns these pushouts into derived pullbacks.
For any chain of faces, each composite is induced by the same
quotient of the original ends. Its identification with that quotient
is unique over the ends. They therefore compose. Applying the correspondence functor and
the universal property of \(\otimes_R\) in \S\ref{pair} gives coherent equivalences
\begin{equation}\label{contractions}
 d_{II'}d_{JI}\simeq d_{JI'},\qquad \Tr_J\simeq \Tr_I d_{JI}.
\end{equation}
For an open path leave the outer ends free. Inserting a unit replaces
one identification by a chain with contractible realization, so the
same calculation applies.

\step{Insertion}
Write \(M_j=d_{J,\{j\}}H\). Contraction to \(j\) gives
\[
 T_j:\ \Tr_J(H)\simeq\Tr_T(M_j)
 \xrightarrow{\Tr_T(t\star M_j)}\Tr_T(M_j)[h]\simeq \Tr_J(H)[h].
\]
By \S\ref{cut}, \(\Tr_J\) takes values in \(D^-_{\rm coh}(R)\) and each \(T_j\) has perfect fibre.
To compare consecutive vertices insert a unit at each vertex,
\[
 x_{i+1}\xrightarrow{H_{i+1}}y_i
      \xrightarrow{\one_T}x_i\xrightarrow{H_i}y_{i-1}.
\]
By the projection formula for the diagonal this identifies \(y_i\) with \(x_i\).
Both projections of the diagonal are the identity, so either
contraction gives the same identification with \eqref{cycle}. Keeping \(y_i\) and contracting
the rest by \eqref{contractions} gives \(\one_T\star M_i\).
Thus \(t\) on this unit induces \(T_i\). The insertions commute in
the homotopy category since they act on distinct factors in even
degree. Contracting the adjacent units into \(H_i\) gives
\begin{equation}\label{insertion}
 \begin{aligned}
 T_i&=\Tr_J(\ldots,t\star H_i,\ldots),\\
 T_{i-1}&=\Tr_J(\ldots,H_i\star t,\ldots).
 \end{aligned}
\end{equation}

\Needspace{6\baselineskip}
\subsection{A family over the simplex}\label{simplex}
Over \(R_J=R[z_j\mid j\in J]/(\sum_jz_j-1)\) form the weighted sum
\begin{equation}\label{family}
 \theta_J=\sum_{j\in J}z_j T_j:
 \Tr_J\rt_R R_J\longrightarrow (\Tr_J\rt_R R_J)[h].
\end{equation}

\begin{lemma}\label{simplexlemma}
For every tuple \(H\), the pair \(F_J(H)=(\Tr_J(H)\rt_R R_J,\theta_J)\)
belongs to \(\mathcal P(R_J)\).
\end{lemma}
\begin{proof}
By contraction to a vertex and \S\ref{cut}, the underlying complex
is bounded above and pseudo-coherent, with perfect generic fibre.
By \eqref{insertion} and Proposition~\ref{period},
for each \(i\) and some \(N_i\) we have
\[
 (T_i-T_{i-1})^{N_i}
   =\Tr_J(\ldots,(t\star H_i-H_i\star t)^{N_i},\ldots)=0 .
\]
Indeed \eqref{cycle} is exact in \(H_i\), so it respects
differences, shifts and composition.

After scalar extension, \(T_0\) is invertible in the Verdier quotient
\(D^-_{\rm coh}(R_J)/\Perf(R_J)\) since its fibre stays perfect.
In the graded endomorphism ring there, \(T_0^{-1}\) commutes with all \(T_i\).
Using \(\sum_j z_j=1\) and telescoping gives
\[
 T_0^{-1}\theta_J
  =1+\sum_{i=1}^b\Bigl(\sum_{j=i}^b z_j\Bigr) T_0^{-1}(T_i-T_{i-1}).
\]
The \(i\)-th summand after \(1\) has \(N_i\)-th power zero.
They commute, so their sum has \(d\)-th power zero for
\(d=1+\sum_i(N_i-1)\), by the monomial argument of \S\ref{glue}.
The finite geometric series gives an inverse. Thus \(\fib\theta_J\)
vanishes in the quotient and is perfect since \(\Perf(R_J)\) is thick.

\end{proof}

\step{Compatibility with faces}
For \(J\to I\) let \(r_{JI}:R_J\to R_I\) kill the omitted coordinates.
After eliminating one coordinate in \(I\), the remaining variables
outside \(I\) form a regular sequence generating the kernel.
Thus \(r_{JI}\) has finite Tor dimension.
We construct a natural transformation of diagrams of \(R\)-linear categories with components \(F_J\) and comparison equivalences
\begin{equation}\label{facepair}
 R_I\rt_{R_J}F_J\simeq F_I d_{JI}\colon
 \mathcal D^{\otimes_R J}\longrightarrow\mathcal P(R_I).
\end{equation}

By \eqref{contractions}, \(\Tr_J\) exhibits the source as a diagram of
\(R\)-linear categories over \(D^-_{\rm coh}(R)\).
In this slice take the right Kan extension of the forgetful
functor \(\mathcal P(R)\to D^-_{\rm coh}(R)\) from \([0]\).
The faces \(J\to[0]\) form the discrete set \(J\), so the value at \(J\)
is a \(J\)-fold fibre product over \(D^-_{\rm coh}(R)\)
\cite[\S4.3.2, Prop.~4.3.3.7, dual]{HTT}. By adjunction the exact
\(R\)-linear functor of \S\ref{values} gives a map of diagrams
\[
 \mathcal D^{\otimes_R J}\longrightarrow
 \mathcal P(R)^{\times_{D^-_{\rm coh}(R)} J},\qquad
 H\longmapsto\bigl(\Tr_J(H),(T_j)_{j\in J}\bigr).
\]
Projection to \(j\) gives \(T_j\) by contraction to \(M_j\).
A face retains the components indexed by \(I\). Since \(R_J\) need not be
finite over \(R\), combine the \(T_j\) in \(D_{\rm qc}(S)\).
For the standard basis \((e_j)\) of \(R^J\) use the square
\[
 \begin{tikzcd}[column sep=3em,row sep=1.5em]
 R^J\ar[r,"w_J"]\ar[d,"\pr_I"']&R_J\ar[d,"r_{JI}"]\\
 R^I\ar[r,"w_I"']&R_I
 \end{tikzcd}
 \qquad w_J(e_j)=z_j,\qquad
 r_{JI}(z_j)=\begin{cases}z_j&j\in I,\\0&j\notin I.\end{cases}
\]
Let \(\mu_J\) denote multiplication in \(R_J\).
The adjoint of \eqref{family} and its \(R_J\)-linear extension are
\[
 \begin{aligned}
 u_J&:\ \Tr_J\xrightarrow{(T_j)} \Tr_J[h]\rt_R R^J
               \xrightarrow{1\otimes w_J}\Tr_J[h]\rt_R R_J,\\
 \theta_J&=(1\otimes\mu_J)(u_J\otimes 1).
 \end{aligned}
\]
The first arrow of \(u_J\) comes from the right Kan extension, the
second from \(r_{JI}w_J=w_I\pr_I\). Under extension of scalars
\[
 R_I\rt_{R_J}(\Tr_J\rt_R R_J)\simeq
 \Tr_J\rt_R R_I\simeq(\Tr_I d_{JI})\rt_R R_I .
\]
Since \(r_{JI}\) preserves multiplication, the adjoint of the extended
arrow is \((1\otimes r_{JI})u_J\). For a chain of faces, associativity
of scalar extension and naturality of the adjunction give the same
formula with the composite projection and algebra map. Hence, naturally in \(H\),
\[
 R_I\rt_{R_J}\theta_J(H)\simeq
    \sum_{i\in I}z_i T_i(d_{JI}H)=\theta_I(d_{JI}H).
\]
This gives \eqref{facepair} for pairs before imposing the conditions of \S\ref{index}.

The construction is exact and \(R\)-linear. The inverse image of
\(\mathcal P(R_J)\) is thick and contains all pure tensors by
Lemma~\ref{simplexlemma}. Their thick closure is \(R\)-linear since
scalars act on the first factor. The universal multilinear functor
factors through it, so the identity does too. This proves \eqref{facepair}.

\subsection{Relative topological Hochschild homology}\label{realization}
Applying \(\mathcal L\Ksp\) to \eqref{facepair} gives the middle square of \(B\)-modules
\[
 \begin{tikzcd}[column sep=3.6em,row sep=1.45em]
 C^{\otimes_B J}\ar[r]\ar[d,"d_{JI}"']&
 \mathcal L\Ksp(\mathcal D^{\otimes_R J})\ar[r,"{\mathcal L\Ksp(F_J)}"]\ar[d]&
 \mathcal L\Ksp(\mathcal P(R_J))\ar[r,"{\mathcal L\operatorname{ind}_{R_J}}"]\ar[d]&
 \mathcal L\Ksp_s(R_J)\ar[d]\\
 C^{\otimes_B I}\ar[r]&
 \mathcal L\Ksp(\mathcal D^{\otimes_R I})\ar[r,"{\mathcal L\Ksp(F_I)}"']&
 \mathcal L\Ksp(\mathcal P(R_I))\ar[r,"{\mathcal L\operatorname{ind}_{R_I}}"']&
 \mathcal L\Ksp_s(R_I).
 \end{tikzcd}
\]
The left square uses \eqref{paths} for the convolutions defining \(d_{JI}\).
The right square uses base change of the index, including its
null-homotopy. Thus the rows are natural for all chains of faces.
By \S\ref{index} the last column is naturally constant at
\(\mathcal L\Ksp_s(R)\simeq\mathcal L\Ksp(k)\simeq B\).

The inclusion \(\mathcal I\to\Delta^{\op}\) is cofinal
\cite[Th.~4.1.3.1]{HTT}. Indeed the opposite comma category at
\([n]\) consists of nonempty nondecreasing lists in \([n]\)
with sublist inclusions. Appending \(n\) contracts it via
\((i_0,\ldots,i_b)\to(i_0,\ldots,i_b,n)\leftarrow(n)\).
Since \(\Delta^{\op}\) has an initial object, \(\mathcal I\) is weakly
contractible. The right column therefore has colimit \(B\).
The left column is the cyclic bar construction over \(B\) restricted
to faces. The lax symmetric monoidal forgetful functor to spectra
gives \(C^{\wedge |J|}\to C^{\otimes_B J}\) and preserves geometric
realizations, which are computed on underlying spectra
\cite[Cor.~4.2.3.5]{HA}. We obtain
\[
 \Theta:\THH(C)\longrightarrow\THH_B(C)\longrightarrow B .
\]

\Needspace{6\baselineskip}
\subsection{The trace of a projector}\label{projector}
\begin{proof}[Proof of Proposition~\ref{traceprop}]
In simplicial degree zero, base change is \(\id_C\), \(R_{[0]}=R\)
and \(z_0=1\). Thus \(m^{-1}\pi_0\Theta\) restricts to \(\delta\).
Additivity of the Dennis trace on cofibre sequences gives the homomorphism
\(\tau=m^{-1}\pi_0\Theta\circ\tr_{\rm D}\) of \S\ref{two}.

Use the spectral model of perfect left \(C^{\op}\)-modules
\cite[Exs.~3.8--3.9, 3.13, 6.2]{CLMPZ}. This gives our Grothendieck
group since cofibration replacement computes homotopy cofibres.
In \cite[Def.~3.1]{CLMPZ} the first arrow acts first. On the generator
\(C\), left multiplication by \(a\) followed by \(b\) gives
\(x\mapsto bax\). Thus Morita invariance in a pointwise cofibrant
model \cite[Th.~4.15, Ex.~4.16]{CLMPZ} gives the first equivalence in
\[
 \THH(\Perf(C))\xleftarrow{\ \sim\ }\THH(C^{\op})
       \xrightarrow{\ \sim\ }\THH(C).
\]
The second reverses the last \(q\) factors in degree \(q\). It sends
\(d_i,s_i\) to \(d_{q-i},s_{q-i}\), respectively, so reversing simplex
coordinates gives the equivalence on realization. It fixes simplicial degree zero.
Thus \(\tr_{\rm D}[P]=\langle\id_P\rangle\) with the zero-simplex
notation of \S\ref{two} \cite[Prop.~6.24, Ex.~6.25]{CLMPZ}.

For \(a:P\to Q\) and \(b:Q\to P\) the two faces give
\(\langle ab\rangle=\langle ba\rangle\). For \(pi=\id_P,\ ip=e\)
as in \S\ref{two}, let \(i_j,p_j\) be the coordinate inclusions
and projections of \(C^r\). Since \(\sum_j i_jp_j=1\) and the
zero-simplex map is additive on \(\pi_0\),
\[
 \langle pi\rangle=\langle e\rangle
   =\sum_j\langle i_jp_j e\rangle=\sum_j\langle p_j e i_j\rangle .
\]
Each \(p_j e i_j\) is left multiplication by \(e_{jj}\).
Applying \(m^{-1}\pi_0\Theta\) gives \(\tau[P]=\sum_j\delta(e_{jj})\).
\end{proof}

\clearpage
\section*{Author contributions and use of AI}
\noindent\emph{Proof strategy.}
Taiqi Wang proposed using \'etale \(K\)-theory in place of the
\(\ell\)-adic realization of noncommutative motives in the conductor
problem. His idea was to use the same theory to compose coherent
kernels and to recover the even and odd parts of geometric
cohomology through the filtration in Lemma~\ref{geometric}.

Following Enlin Yang's suggestion to compare the two sides directly
on the diagonal, inspired by the non-acyclicity class of Yang and
Zhao, Wang proposed carrying out the comparison in \(K\)-theory
and \(G\)-theory. In particular, he proposed establishing the relation
between the diagonal and the Galois graph projectors in
\(\Ksp_0(\Perf(C))\) before taking any numerical trace.

Wang also proposed applying the Dennis trace to topological
Hochschild homology (\(\THH\)) to evaluate this relation.
The point is to use one additive map on the whole relation
\eqref{reduced}. A common period on the diagonal then gives the same
finite truncation procedure for every term, without a separate
comparison of actions after realization.

\smallskip\noindent\emph{Use of AI and responsibility.}
Under Wang's direction, ChatGPT worked out the proposed arguments,
explored alternatives, performed calculations and assisted with
drafting and revision. Wang evaluated the arguments and revised
the manuscript. As sole author, Taiqi Wang takes full responsibility
for the content of this paper, including the correctness of all
statements and proofs.

\par\smallskip
\begingroup
\renewcommand{\bibliofont}{\small}
\let\bibstart\thebibliography
\renewcommand{\thebibliography}[1]{\bibstart{#1}\setlength{\itemsep}{2pt plus .5pt}}

\endgroup
\end{document}